\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hmargin=1in,vmargin=0.9in]{geometry}
\usepackage{hyperref}
\hypersetup{hidelinks,pdftitle={Singularity and recovery of Gibbs states in the Edwards-Anderson model},pdfauthor={Yan Ru Pei},pdfkeywords={Edwards-Anderson model, metastates, Gibbs measures, mutual singularity, link overlap, conditional expectation}}
\newcommand{\E}{\mathbb E}
\newcommand{\Z}{\mathbb Z}

\newcommand{\pr}{\mathbb P}
\newcommand{\I}{\mathcal I}
\newcommand{\G}{\mathcal G}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\title{\bfseries Singularity and recovery of Gibbs states\\in the Edwards--Anderson model}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 12, 2026\\[4pt]\small\DOI{10.5281/zenodo.25128239}}
\begin{document}
\maketitle
\begin{abstract}
In the zero-field Edwards--Anderson model with independent standard Gaussian couplings, draw two Gibbs states independently at the same disorder from covariant metastates. We prove that their spin-flip symmetrizations are almost surely equal or mutually singular. If a covariant metastate has an atom after symmetrization, all such metastates agree after symmetrization and are uniform on the same finite set. We also consider the inverse problem of recovering the spin-flip symmetrization of the sampled state from the couplings and one spin configuration. The conditional law of the symmetrized state is either a point mass almost surely or atomless almost surely. The alternative is common to all covariant metastates. The proof uses changes of finitely many couplings and a comparison between two sampling laws with the same marginals. We identify the mean squared error for recovering bond expectations as a limit of finite-box prediction errors. In two dimensions, a sufficiently fast decay of these errors rules out site order. The results hold at every fixed positive finite temperature.
\end{abstract}

\section{Two ways to compare states}

Suppose we know the couplings of a spin glass. If we draw two equilibrium states independently, can their distributions on spin configurations overlap without coinciding? A related experiment draws just one equilibrium state and then a configuration from it. Can we recover the spin-flip symmetrization of the state that was drawn? Even if almost every pair of distinct states is mutually singular, the second question requires a separate argument. For example, a random line through a square can be sampled by choosing its slope and intercept with a density on a suitable rectangle. Uniform length measures on distinct chords are mutually singular, but one point sampled from such a chord generally leaves its slope undetermined.

We work on $\Z^d$, $d\ge2$, with independent standard Gaussian couplings $J_e$ on nearest-neighbor edges, no external field and fixed $0<\beta<\infty$. For a configuration $S$ of signs write $X_e=S_xS_y$ on $e=xy$. A Gibbs state $\Gamma$ has conditional probabilities in every finite box, given the exterior, proportional to
\[
 \exp\left(\beta\sum_{e\text{ meeting the box}} J_e X_e\right).
\]
Write $\Gamma(f)$ for expectation in this state. Opposite configurations have the same bond products, and the products determine the configuration up to a global sign. We study the even state
$\lambda=(\Gamma+\Gamma\circ(-{\rm id})^{-1})/2$, equivalently the distribution of all bond products.

A metastate $\kappa_J$ is a probability kernel on Gibbs states. Throughout, covariance means both translation covariance and covariance under every fixed finitely supported displacement $s$ of the couplings. The latter says that $\kappa_{J+s}$ is the image of $\kappa_J$ under
\begin{equation}\label{tilt}
 L_s\Gamma=\frac{\exp(\beta s\cdot X)}{Z_\Gamma(s)}\Gamma,\qquad
 Z_\Gamma(s)=\Gamma(\exp(\beta s\cdot X)),
\end{equation}
almost surely for each $s$. The even metastate is the image under symmetrization. This image still has both covariances. All assertions about kernels are up to null sets. We use the following sampling order,
\[
 J,\qquad \Gamma\sim\kappa_J,\qquad S\sim\Gamma .
\]
We call $\Gamma$ the parent of $S$. The two laws we compare are the prior of $\lambda$ given $J$ and its posterior given $(J,S)$. Write $\rho_J=\int\Gamma\,d\kappa_J$ for the average state. By the stationary law theorem \cite[Theorem~1]{stationary} the law $\nu$ of $(J,S)$ is common to all these experiments and $\rho_J$ is symmetric.

\begin{theorem}\label{sing}
Exactly one of the following holds.
\begin{enumerate}
\item Every even metastate is atomless almost surely. Its sampled state is almost surely mutually singular with $\rho_J$.
\item There is a unique even metastate. Almost surely it is uniform on a finite set of pairwise mutually singular states, of deterministic cardinality.
\end{enumerate}
In particular, for any two covariant metastates, possibly the same, conditionally independent draws at fixed $J$ have even states that are almost surely equal or mutually singular.
\end{theorem}

\begin{theorem}\label{rec}
The conditional law of $\lambda$ given $(J,S)$ is either almost surely a point mass or almost surely atomless. The same alternative holds for all covariant metastates. In the point mass case the even metastate is unique, and for each $n\ge1$ the joint law of $J$ and the bond products of $n$ independent replicas from the same parent is ergodic under translations.
\end{theorem}

Theorems~\ref{sing} and \ref{rec} do not decide which cases occur at low temperature. In particular an atomless law of parents given the couplings need not by itself imply ambiguity when a configuration is also observed. We will express the recovery criterion using a deterministic mean squared error. We also derive a prediction identity for a single bond conditional on the whole first sample, the couplings and every translation-invariant observation of the replicas. Theorem~\ref{thermo} identifies the large-box error $A(u)$ when the sample is known and the conditional variance of each coupling given its noisy measurement alone is $u$. On the square lattice, if $A(u)=O(u(\log(1/u))^3)$ along a sequence $u\downarrow0$, the mean squared site overlap of two independent replicas in a free square tends to zero as its side grows (Theorem~\ref{order}). We do not establish this rate at low temperature.

\paragraph{Related results.}
For the metastate construction and its interpretation see Newman, Read and Stein \cite{mas}. Read \cite[Sec.~III, (3.26)--(3.32)]{complexity} treats the information in a configuration about its parent and its pure component. His structural analysis \cite[Sec.~VII, after Proposition~6]{read} discusses the equal-or-singular alternative for independent parents in mixed spin glasses. We prove Theorem~\ref{sing} for nearest-neighbor interactions, working modulo the global spin flip. Our proof uses neither additional interaction terms nor an assumption of indecomposability. The atom tests below concern parents, including their conditional law after one sample. A different question is whether the pure components within a given parent are atoms.

The proof compares the actual joint law of the parent and the sample with the law in which they are independent given $J$. The key is to show that weighting a parent by the mass of a certain set of configurations preserves covariance under coupling changes. We do this by integrating out the parent in a product of two copies of its indicator. An invariant function of two configurations then suffices. For related invariance identities for spatial overlaps see Arguin and Damron \cite[Theorem~4.1]{ad}. Our spatial prediction rule has the linear Ghirlanda--Guerra form \cite{gg}. Read \cite[(81)--(82)]{read} gives identities with a larger class of tests under mixed-interaction and indecomposability assumptions. We use the stationary law theorem for the nearest-neighbor model and give a local conditional identity before spatial averaging.

\section{The posterior of a parent}\label{prelim}

We record some measure-theoretic details. All random objects take values in standard Borel spaces. Translations act jointly on the environment, configurations and measures. All conditioning fields are completed. Use cubes growing about the origin for spatial averages. An invariant bounded random variable on a stationary field is an $L^2$ limit of spatial averages of bounded local functions. Indeed approximate by local functions and use the mean ergodic theorem. In particular an invariant variable of the couplings and a finite number of configurations is measurable off any fixed finite set of coordinates. It is unchanged by a fixed finite displacement of $J$ whenever the displaced law is equivalent to the original one. To see the last conclusion directly, choose a subsequence of the approximating averages with almost sure convergence and with the effect of the displacement tending uniformly to zero. For each local function only a bounded number of summands see the changed coordinates.

The law $\nu$ is ergodic. On conditioning on any invariant event of positive probability, the disorder law stays the same by ergodicity of the independent couplings. The event is measurable outside every finite spin box, so the conditional law is still Gibbs given $J$. Stationary uniqueness implies that conditioning has left $\nu$ unchanged. The same argument by conditional expectation shows that any invariant variable on a stationary extension is independent of $(J,S)$: the conditional probability of each of its events is invariant on the ergodic factor.

Covariant metastates exist here. Root a free cube uniformly, translating the couplings and the full finite Gibbs measure together, and fill missing edges with independent couplings and missing spins with independent fair signs. The disorder marginal is fixed and the space of spin measures is compact. Any weak subsequential limit is stationary by the root average. For each local Gibbs identity, the expected absolute error vanishes in the limit by continuity on cylinder tests and the vanishing probability of meeting the boundary. This gives the Gibbs property almost surely using a countable determining class. For fixed $s$, the law of $(J+s,L_s\Gamma)$ in the limit is the original law weighted by $\exp(s\cdot J-|s|^2/2)$. This change of variables holds on each root for which the perturbed edges are inside, the map on measures is continuous and the density has bounded second moment. Disintegration gives the required covariance.

\subsection{Two changes of measure}

Let $K=K_{J,S}$ be the conditional law of $\Gamma$ given $(J,S)$. Put
\[
 m_e=\Gamma(X_e),\qquad z_e=\E[m_e\mid J,S],\qquad b_e=\rho_J(X_e).
\]
For fixed $s$, write $h_s=\int Z_\Gamma(s)^{-1}K(d\Gamma)$. From the sampling rule and \eqref{tilt},
\begin{align}
 \rho_{J+s}(dS)&=\exp(\beta s\cdot X)\,h_s\,\rho_J(dS),\label{rho}\\
 K_{J+s,S}&=(L_s)_\#\left(\frac{K(d\Gamma)}{Z_\Gamma(s)h_s}\right).\label{K}
\end{align}
Indeed, under the map on the parents the conditional density change for the configuration is $\exp(\beta s\cdot X)/Z_\Gamma(s)$. Integrating and then conditioning gives both identities. All factors are bounded above and below by positive constants depending on $s$. Finite translations of the disorder are equivalent changes of Gaussian measure. In particular these identities hold simultaneously for all rational finite $s$ on one full-measure set. For arbitrary real $s$ we use them almost surely for each fixed $s$.

Since the left side of \eqref{rho} is fixed by the stationary law theorem, so is $h_s$ for rational $s$. For a displacement $v$ on one edge $e$ put $t=\tanh(\beta v)$. Then
\begin{equation}\label{stieltjes}
 \cosh(\beta v)h_{v1_e}=\E[(1+t m_e)^{-1}\mid J,S].
\end{equation}
Expansion at zero determines every conditional moment of $m_e$ and hence its conditional distribution, since $|m_e|\le1$. In particular $z_e$ and the conditional variance are common to all metastates. The same is true given $J$ alone by integration. This argument fixes individual bond laws and does not assume that they determine a joint law. Replacing a parent by its even state before sampling gives another covariant metastate. Thus we may use that experiment to compute $z_e$, which is even in $S$ by symmetry.

Write $\|v\|^2=\sum_{i=1}^d\E[v_{e_i}^2]$ for random bond fields, with $e_i$ the edge from zero in positive direction $i$. Define
\begin{equation}\label{risk}
 q_0=\|b\|^2,\qquad q=\|m\|^2,\qquad
 a_0=\|m-z\|^2=q-\|z\|^2 .
\end{equation}
The number $a_0$ is the risk of the optimal squared-error prediction of the bond expectations from one sample and exact couplings, per site.

\subsection{Recovery and conditional atoms}

We first prove that $a_0=0$ if and only if $\lambda$ is measurable from $(J,S)$. Only the forward implication needs proof. By stationarity $m_e=z_e$ for every edge simultaneously. For each rational finite $s$ use \eqref{K} and equivalence to get, almost surely,
\[
 (L_s\Gamma)(X_e)=z_e(J+s,S).
\]
The same statements hold at once for two independent draws from $K_{J,S}$. On each finite edge set the gradients of their log partition functions $\log Z_\Gamma(s)$ agree on a dense set, hence everywhere. Both functions vanish at zero, so their bond distributions agree on every finite set. This proves equality of the even states. Two independent conditional draws that agree almost surely have a point mass as their common law.

Conversely, suppose the image of $K$ on even states has an atom with positive probability. The decreasing list of its positive atom masses, padded with zeros if finite, is measurable and translation invariant. Measurability follows, for instance, by counting atoms above each rational threshold using the measurable mass of a singleton. Ergodicity makes the list deterministic. The change \eqref{K} projects to the even states since symmetrization commutes with the tilt and $Z_\Gamma$ is even-state measurable. An atom at $\lambda$ of mass $w$ is carried to one of mass
\[
 \frac{w}{Z_\lambda(s)h_s}.
\]
For rational $s$ this belongs to the same fixed list almost surely, simultaneously for all atoms and such $s$. The expression is positive and continuous on each finite-dimensional parameter space. The list has no positive accumulation point, so connectedness forces the expression to equal $w$ everywhere. Thus $h_s=1/Z_\lambda(s)$. Comparing the first two coefficients in \eqref{stieltjes} makes every conditional variance zero.

This proves the alternatives in Theorem~\ref{rec}. In the zero-risk case any two even metastates agree. Apply recovery to their equal mixture. Since the law of $(J,S)$ is common, its posterior is the equal mixture of the two posteriors. A point mass forces both to be the same, which also gives equality of the original even kernels upon averaging over $S$.

\section{Singularity for independent draws}\label{indep}

In this section take $\kappa$ supported on even states and write $\Gamma$ for such a state. Compare the two stationary laws
\begin{align*}
 P(dJ,d\Gamma,dS)&=\pr(dJ)\kappa_J(d\Gamma)\Gamma(dS),\\
 P^\circ(dJ,d\Gamma,dS)&=\pr(dJ)\kappa_J(d\Gamma)\rho_J(dS).
\end{align*}
Here $\pr(dJ)$ is the product Gaussian measure. The marginals of $(J,\Gamma)$ and of $(J,S)$ agree between the two laws. Let $r$ be the density of the absolutely continuous part of $P$ relative to $P^\circ$. Take $R=1_{\{0<r<\infty\}}$, defined up to $P^\circ$-null sets. Then $r$ and $R$ are invariant under joint translations. For fixed $s$, by \eqref{rho} and the transformation of the spin law in \eqref{tilt},
\begin{equation}\label{density}
 r(J+s,L_s\Gamma,S)=\frac{r(J,\Gamma,S)}{Z_\Gamma(s)h_s}
 \quad P^\circ\text{-almost surely}.
\end{equation}
To verify this, pull the two conditional laws at $J+s$ back by the invertible map on parents. Their densities with respect to their own laws at $J$ are $\exp(\beta s\cdot X)/Z_\Gamma(s)$ and $\exp(\beta s\cdot X)h_s$. Equivalent changes of measure preserve the singular part's null support. The common change of disorder density cancels. Thus $R$ is unchanged by the transformation in \eqref{density}.

\subsection{Preserving covariance after weighting}

\begin{lemma}\label{section}
For $g(J,\Gamma)=\int R(J,\Gamma,S)\rho_J(dS)$ we have
\[
 g(J+s,L_s\Gamma)=g(J,\Gamma)
\]
almost surely for each fixed finite $s$.
\end{lemma}
\begin{proof}
First let $S,T$ be independent with common law $\rho_J$ given $J$. For every bounded translation-invariant $F(J,S,T)$,
\begin{equation}\label{orth}
 \int F(J,S,T)\big(X_e(T)-z_e(J,T)\big)\rho_J(dT)=0
 \quad \nu\text{-almost surely in }(J,S).
\end{equation}
Indeed the conditional expectation of $F$ given $(J,S)$ is constant by ergodicity. The joint law with $J$ displaced by $s$ and the configurations unchanged is equivalent by \eqref{rho}. Thus $F(J+s,S,T)=F(J,S,T)$ almost surely by the averaging observation in Section~\ref{prelim}. The same constant is obtained by integrating $F(J,S,T)$ against $\rho_{J+s}(dT)$ for every rational finite $s$, simultaneously for almost every $(J,S)$. Differentiate the density in \eqref{rho} at zero along edge $e$. Its derivative divided by $\beta$ is $X_e(T)-z_e(J,T)$. Boundedness near zero justifies this step using rational differences.

Apply \eqref{orth} with
\[
 F(J,S,T)=\int R(J,\Gamma,S)R(J,\Gamma,T)\,\kappa_J(d\Gamma).
\]
This kernel is invariant by translation covariance. Multiply \eqref{orth} by $X_e(S)-z_e(J,S)$ and integrate in $S$. The result is the integral against $\kappa_J$ of a square. Consequently
\begin{equation}\label{cancel}
 \int R(J,\Gamma,S)\big(X_e(S)-z_e(J,S)\big)\rho_J(dS)=0
\end{equation}
almost surely in $(J,\Gamma)$. No ergodicity assumption about the parent law was needed.

For fixed $J,\Gamma$ consider the smooth function on any finite set of displacement coordinates
\[
 G(s)=\int R(J,\Gamma,S)\exp(\beta s\cdot X)h_s\,\rho_J(dS).
\]
For each fixed $s$ this equals $g(J+s,L_s\Gamma)$ almost surely by \eqref{density}. By \eqref{K}, $\partial_{s_e}\log h_s=-\beta z_e(J+s,S)$ almost surely for each fixed $s$. It follows that $\partial_{s_e}G(s)$ vanishes at every rational point simultaneously, by \eqref{cancel} at the shifted arguments and equivalence of the transformed parent law. Differentiation is legitimate since the integrands and their derivatives are uniformly bounded on compact parameter sets. Hence $G$ is constant. Evaluating at zero and at the specified $s$ proves the lemma.
\end{proof}

\subsection{The cost of a nonsingular part}

Suppose $c=\E_{P^\circ}R>0$. The conditional law under $P^\circ$ of $r$ given $(J,S)$ is deterministic by invariance of $r$ and ergodicity of the marginal. In particular the section of $R$ in the parent variable has $\kappa_J$-mass $c$. Write
\[
 K^0_{J,S}(d\Gamma)=R(J,\Gamma,S)\kappa_J(d\Gamma)/c .
\]
For any fixed $s$ the distribution of $\log r$ on the positive section under $K^0$ is unchanged when evaluated at $(J+s,L_s\Gamma,S)$. This follows from the same deterministic conditional law, coupling covariance and the invariance of $R$. The difference of the two logarithms is bounded by \eqref{density}. Truncate both logarithms to $[-N,N]$, subtract and send $N$ to infinity by dominated convergence for the difference. We get
\begin{equation}\label{logh}
 \log h_s=-\int\log Z_\Gamma(s)\,K^0_{J,S}(d\Gamma).
\end{equation}
On one edge, cancel the common hyperbolic cosine in \eqref{stieltjes} and \eqref{logh}. With $t=\tanh(\beta v)$,
\[
 \log\int(1+t m_e)^{-1}dK=-\int\log(1+t m_e)dK^0 .
\]
The identity holds on a dense set of $t$ almost surely. Comparing the quadratic terms yields
\begin{equation}\label{double}
 \int m_e^2\,dK^0=2\int m_e^2\,dK-z_e^2 .
\end{equation}
This would add the conditional variance to the second moment on changing from $K$ to $K^0$.

But after integration in $S$ the kernel $K^0$ gives exactly $g(J,\Gamma)\kappa_J(d\Gamma)/c$. This is a probability kernel and is a covariant metastate by Lemma~\ref{section} and translation invariance. Its second moment for each bond agrees with the original one by Section~\ref{prelim}. Integrating \eqref{double} proves $a_0=0$.

\begin{proof}[Conclusion of Theorem~\ref{sing}]
If $P$ has a nonzero absolutely continuous part, $K$ is a point mass almost surely by recovery and its absolutely continuous part relative to $\kappa_J$ has positive mass on average. This follows also by disintegrating a common null support for the singular part under the common marginal $\nu$. Hence $\kappa_J$ has atoms with positive probability. Conversely any atoms give a nonzero absolutely continuous part: a law with conditional kernel $K$ singular to $\kappa_J$ almost surely could never sample one of its atoms.

When there are atoms, the largest mass and its finite multiplicity are deterministic by ergodicity of $J$. Uniform choice among the largest atoms gives a covariant even metastate since the action in \eqref{tilt} is bijective. By uniqueness in the recovery case it must equal $\kappa_J$. For almost every $J$ the different atoms give mutually singular spin measures, since the decoder from $(J,S)$ recovers the atom almost surely under each one.

Otherwise $P\perp P^\circ$ for every even metastate. Disintegrating a separating set over $(J,\Gamma)$ shows $\Gamma\perp\rho_J$ almost surely. Given this parent and $J$, any independent parent from any even metastate gives zero mass almost surely to the same $\rho_J$-null section, since its average is $\rho_J$. This proves the pair assertion as well.
\end{proof}

\section{Predictions from invariant events}

Given $(J,\Gamma)$, take independent replicas $S^1,S^2,\ldots$ from $\Gamma$. Write $X^j$ for their bond products and $\I_n$ for the invariant field of $(J,S^1,\ldots,S^n)$ under translations. For $i\ne j$ let $Q_{ij}$ be the $L^2$ limit of the spatial averages of
$\sum_{\ell=1}^d X_{e_\ell}^i X_{e_\ell}^j$. These are link overlaps per site and $\E Q_{ij}=q$.

\begin{theorem}\label{pred}
Write $\mathcal D_n=\sigma(J,S^1)\vee\I_n$. For every edge $e$ and $n\ge2$,
\begin{align}
 n\,\E[m_e\mid\mathcal D_n]
 &=z_e(J,S^1)+\sum_{j=2}^n\E[X_e^j\mid\mathcal D_n],\label{local}\\
 n\,\E[Q_{1,n+1}\mid\I_n]
 &=q+\sum_{j=2}^n Q_{1j}.\label{gg}
\end{align}
\end{theorem}
\begin{proof}
Take bounded invariant $F$ of the first $n$ samples and $J$. Its conditional expectation given $(J,S^1)$ is the constant $\E F$. Displacing $J$ and leaving the configurations fixed gives an equivalent joint law: given the original parent the spin density changes by a product of bounded positive factors, and the disorder change is equivalent. As for \eqref{orth}, $F$ is unchanged by each fixed displacement. By covariance, the density of the new conditional spin law at $J+s$ relative to the original experiment, retaining the original parent as integration variable, is
\[
 \exp\left(\beta s\cdot\sum_{j=1}^n X^j\right) Z_\Gamma(s)^{-n}.
\]
Its conditional mean given $(J,S^1)$ is $\exp(\beta s\cdot X^1)h_s(J,S^1)$. Thus the expectation of its product with $F$ given $(J,S^1)$ is this last expression times $\E F$. Differentiating at zero as in \eqref{orth} and canceling the first spin term proves \eqref{local}, since we may test against every such $F$ and every bounded function of $(J,S^1)$.

Multiply \eqref{local} by $X_e^1$, condition on $\I_n$ and sum over outgoing bonds. The contribution from $z$ equals $q$ since $\I_n$ is independent of $(J,S^1)$. Each remaining term on the right is its spatial average in the sense of conditional expectation on the invariant field. On the left replace $m_e$ by $X_e^{n+1}$ by conditional independence. A spatial average inside the conditional expectation leaves it unchanged. This gives \eqref{gg}.
\end{proof}

\begin{proof}[Ergodicity in Theorem~\ref{rec}]
Suppose $a_0=0$. It suffices to work with an even metastate since symmetrizing the parent preserves the whole array of bond products. In this case the decoder recovers $\Gamma$ from $(J,X^1)$: the law given $(J,S^1)$ is unchanged by flipping $S^1$, so the decoder factors through $X^1$.

For an invariant event $B$ of $(J,X^1,X^2)$ write $p=\pr(B)$. As in the previous proof use displacements $s$ before differentiation. Given $(J,S^1)$ the parent is now known, so the factor for the first spin cancels and
\[
 \int 1_B(J,X^1,X(T))\,\exp(\beta s\cdot X(T))\,\Gamma(dT)
 =p Z_\Gamma(s).
\]
This holds simultaneously for rational finite $s$. The transforms determine all finite bond marginals. Thus, for almost every $(J,S^1)$, the indicator as a function of the second bond field is equal to $p$ almost surely. This proves ergodicity for two replicas.

For completeness let $D=(J,\Gamma)$ and $P_D$ be the bond law of $\Gamma$. The pair law including $D$ is ergodic since $D$ is recovered from the first replica and $J$. Suppose by induction that the product over $D$ of $n-1$ copies is ergodic. Let $F(D,x,y)$ be a bounded invariant function of $n$ copies, with $x$ the first $n-1$ and $y$ the last, and subtract its mean. Its average in $y$ vanishes by induction. The kernel
\[
 \int F(D,x,y)F(D,x,y')\,P_D^{\otimes(n-1)}(dx)
\]
is invariant on the pair law, hence constant. Its mean is zero by integration in $y,y'$. Consequently for each bounded cylinder function $v$, the integral of $F(D,x,y)v(y)$ in $y$ has mean square zero. A countable determining class gives $F=0$ almost surely. This proves the assertion for all finite powers.
\end{proof}

\subsection{An upper bound and a lower bound for recovery error}

Let $\G=\bigcap_R\sigma(J,S_{B_R^c})$ with $B_R=[-R,R]^d\cap\Z^d$. Define
\[
 a_e=\E_\nu[X_e\mid\G],\qquad q_*=\|a\|^2,\qquad
 D_0=q-q_0,\quad \Delta=q_*-q .
\]
Here and below an inner product of bond fields uses the sum of the expectations over outgoing directions. The Gibbs property gives $\E[a_e\mid J,\Gamma]=m_e$ by passing to the limit in the conditional predictions with the exterior of a box given. Indeed the prediction with those pins is the same whether or not $\Gamma$ is given, once the box contains $e$. For the same reason $z$ is $\G$-measurable: given $J$ and the exterior spins, the interior sample carries no additional information about $\Gamma$.

\begin{theorem}\label{bounds}
Both gaps are nonnegative, and
\begin{equation}\label{harmonic}
 \frac12\Var Q_{12}\ \le\ (q_*-q_0)a_0\ \le\ D_0\Delta .
\end{equation}
Moreover $a_0=0$ when $q_*=q_0$.
\end{theorem}
\begin{proof}
The two gaps are $\|m-b\|^2$ and $\|a-m\|^2$. Also
\[
 \langle a-b,z-b\rangle=\langle a-b,m-b\rangle=D_0,\qquad
 \|z-b\|^2=D_0-a_0 .
\]
Cauchy--Schwarz gives the upper bound, including the stated zero case by $a_0\le D_0$.

Let $U=\E[Q_{12}\mid J,\Gamma,S^1]$. By independence of replicas given the parent,
$\Var U=\Cov(Q_{12},Q_{13})=\Var(Q_{12})/2$, using \eqref{gg} for $n=2$. The variable $U$ is the spatial average in $L^2$ of $\sum_e X_e^1 m_e$, where $e$ here ranges over outgoing edges. In this average $X^1$ may be replaced by $a^1=a(J,S^1)$. To see this, test against any bounded invariant variable of $(J,\Gamma,S^1)$. It can be approximated by averages of functions local in $S^1$, allowing arbitrary dependence on $(J,\Gamma)$, and hence is measurable given $(J,\Gamma)$ and the exterior of each box. Conditioning inside the box replaces $X^1$ by the pinned mean. Let the box grow and use reverse martingale convergence. This proves the replacement.

The spatial averages of $\sum_e b_e m_e$ and $\sum_e(a^1_e-b_e)z_e(J,S^1)$ are $q_0$ and $D_0$, respectively. For the first, condition the spatial averages of $\sum_e b_e X^1_e$ on $(J,\Gamma)$. Before conditioning they converge in $L^2$ to $q_0$ by ergodicity of $(J,S^1)$, so the same holds after conditioning. The second follows directly by that ergodicity and the inner products above. Thus $U-q$ is the spatial average of
$\sum_e(a_e^1-b_e)(m_e-z_e(J,S^1))$. Apply Cauchy--Schwarz on each averaging cube. The spatial mean of $\sum_e(a_e^1-b_e)^2$ tends to the constant $q_*-q_0$ by ergodicity. The other squared factor is bounded and has expectation $a_0$. Passing to the limit proves the first inequality.
\end{proof}

\section{Observing a sample with noisy couplings}\label{noise}

On a free cube $\Lambda_L=\{1,\ldots,L\}^d$ with $V=L^d$ sites and internal edge set $E_L$, let $\mu_{L,J}$ be the Gibbs law. Put $m_L=\mu_{L,J}(X)$ and $q_L=V^{-1}\E|m_L|^2$. For a sample $S$ from this law, also observe
\[
 Y=rJ+\sqrt u\,G,\qquad 0<u<1,\qquad r=\sqrt{1-u},
\]
where $G$ is an independent standard Gaussian vector. We use $r$ here for the correlation. In the infinite model use the same observation rule on every edge. In both experiments form
\begin{equation}\label{H}
 H=\beta J+\sqrt t\,G+tX=(\beta/r)Y+tX,\qquad
 t=\beta^2u/(1-u).
\end{equation}
Define the squared error per site as in \cite[Sec.~4]{predict},
\[
 A_L(u)=V^{-1}\E|m_L-\E[m_L\mid Y,S]|^2 .
\]
At $u=0$ this error is zero for every finite box.

\begin{theorem}\label{thermo}
We have $q_L\to q$. For each $0<u<1$,
\begin{align}
 \lim_{L\to\infty} A_L(u)=A(u)
 &=q-\|\E[m\mid H]\|^2
 =a_0+\|z-\E[z\mid Y,S]\|^2,\label{limit}\\
 \lim_{u\downarrow0} A(u)&=a_0 .\label{jump}
\end{align}
In the infinite experiment $\E[m\mid Y,S]=\E[m\mid H]$.
\end{theorem}

\subsection{A score determined by the stationary law}

From \eqref{rho}, for a smooth bounded cylinder test $f(J,S)$ with bounded first derivatives, Gaussian integration by parts gives
\begin{equation}\label{score}
 \E[J_e f-\partial_{J_e}f]=\beta\E[(X_e-m_e)f].
\end{equation}
Indeed differentiate the law at $J+v1_e$ at zero, using the Gaussian change of density on one side and \eqref{rho} on the other. The spin density derivative is $\beta(X_e-z_e)$, and its product with $f$ has the same expectation as with $m_e$ in place of $z_e$. Taking $f=X_e$ and using $\E[m_e X_e]=\E[m_e^2]$ gives
\[
 q=d-\beta^{-1}\sum_{i=1}^d\E[J_{e_i}X_{e_i}],
\]
where $e_i$ ranges over outgoing bonds. The same identity holds in the free cube, with $m_L$ in place of $m$, summing over all edges and replacing $d$ by $|E_L|/V$ after normalization. Uniform rooting gives local convergence to $\nu$ by Section~\ref{prelim}. Uniform integrability of the Gaussian coordinates gives $q_L\to q$.

For tests of $(Y,S)$, apply \eqref{score} and Gaussian integration by parts in $G$ to remove the derivatives in $Y$. Indeed $\E[G_e f(Y,S)]=\sqrt u\,\E[\partial_{Y_e}f(Y,S)]$. Using $J-rY=uJ-r\sqrt u\,G$ and density of the tests gives
\begin{equation}\label{post}
 \E[m_e\mid Y,S]=X_e-\frac{\E[J_e\mid Y,S]-rY_e}{\beta u}.
\end{equation}
The same calculation works in every free box.

\subsection{Approximating the posterior by a free block}

Let $B$ be a cube of side $R$, $I$ its internal edges. Under the free law on $B$, given $Y_I,S_B$, the density of $J_I$ is proportional to
\begin{equation}\label{block}
 \exp\big(-|J_I-rY_I|^2/(2u)+\beta J_I\cdot X_I\big)
 \left(\sum_{s\in\{-1,1\}^B}\exp(\beta J_I\cdot X_I(s))\right)^{-1}.
\end{equation}
Its negative log density has Hessian at least $I_{\rm mat}/u$, with $I_{\rm mat}$ the identity matrix. Its mean depends only on $rY_I+\beta u X_I=r^2H_I/\beta$. Thus the free predictor in \eqref{post} is a continuous bounded function $f_B(H_I)$, with each entry in $[-1,1]$. Continuity follows by Gaussian domination on compact sets.

We claim that in the infinite model, and also in a free cube containing $B$ with the corresponding finite means,
\begin{equation}\label{surface}
 \E\sum_{e\in I}|\E[m_e\mid Y,S]-f_{B,e}(H_I)|^2
 \le C_{\beta,d} R^{d-1}/u .
\end{equation}
As reference take the product of the free joint law on $(J_I,Y_I,S_B)$ and the actual marginal on all remaining coordinates. In a finite cube the relative entropy of the actual joint law with respect to this product is at most
$2\beta\E\sum_{e\text{ crossing }B}|J_e|$. Indeed deleting the crossing interactions changes the log spin probabilities by at most the indicated sum before expectation. The laws of $J$ and of $Y$ given $J$ are unchanged. The resulting law is a product across the indicated groups. Replacing the second factor by the true marginal can only decrease the divergence by the chain rule.

The bound passes to the infinite model. For fixed $B$, uniformly root larger free cubes as above, restricting to roots whose translated cubes contain $B$. The probability of this restriction tends to one. The free $B$ factor is the same at every retained root, so joint convexity preserves the bound on mixing over roots. The laws on both sides converge locally to the indicated joint law and product law. Use lower semicontinuity on finite windows and then take the supremum over windows. This argument allows the exterior spins to depend on the interior disorder.

By the chain rule the expected divergence of the actual law of $J_I$ given all $Y,S$ from \eqref{block} is at most the same surface bound. The squared distance of the two means is at most $2u$ times the divergence. In fact \eqref{block} has centered log moment generating function at vector $v$ bounded by $u|v|^2/2$. Apply \cite[Lemma~3]{stationary} to the clipped linear functional, then remove clipping by dominated convergence for the means and Fatou's lemma for the exponential. Optimizing the linear test in the entropy inequality gives the claimed mean bound. Now \eqref{post} proves \eqref{surface}.

\begin{proof}[Conclusion of Theorem~\ref{thermo}]
Since $H$ is observed from $(Y,S)$, the squared distance between the projections on these two fields over the edges of $B$ is bounded in expectation by \eqref{surface}. Divide by $R^d$ and let $R$ grow. Stationarity gives equality of the two predictors on every bond.

For the free cube average \eqref{surface} over all translates of $B$ contained in the cube. Normalize each edge sum by $R^d$. Each edge away from the boundary occurs $(R-1)R^{d-1}$ times, and the fraction of edges near the boundary is $O_d(R/L)$. By boundedness and Cauchy--Schwarz the difference between the per-site expected squared full predictor and the averaged local squared predictor is at most
\[
 C_{\beta,d}\big((uR)^{-1/2}+1/R+R/L\big)
\]
for $L\ge 2R$. At fixed $R$ the averaged local quantity converges to its stationary counterpart by rooted convergence and continuity. In that system the same comparison follows directly from \eqref{surface}. Send $R$ to infinity at fixed $u$. Together with $q_L\to q$ this proves the first equality in \eqref{limit}.

Since $G$ is independent, $\E[m\mid Y,S]=\E[z\mid Y,S]$. Orthogonality proves the second equality. For any bounded continuous cylinder function of $(J,S)$, replacing $J$ by $Y$ incurs a mean squared error tending to zero as $u$ decreases to zero. Approximate $z_e$ by such tests in $L^2$ to obtain \eqref{jump}.
\end{proof}

\section{Three prediction errors on the square lattice}\label{square}

Take $d=2$ and free squares. If we discard the sample and keep the noisy couplings, the prediction error becomes
\[
 D_L(u)=V^{-1}\E|m_L-\E[m_L\mid Y]|^2 .
\]
In another experiment we know $J$ exactly and use noisy bond products to predict $X$. Write
\[
 M_L(t)=V^{-1}\E|\E[X\mid J,\sqrt t\,X+G]|^2,\qquad
 M(t)=\|\E[X\mid J,\sqrt t\,X+G]\|^2 ,
\]
where the second experiment in this display uses the infinite system. The gain in the finite system over knowing only $J$ is $M_L(t)-q_L$.

For $k\ge2$ put
\[
 U_k=\binom{k}{2}^{-1}\sum_{i<j}X^i\cdot X^j,\qquad
 P_k(h)=\lim_{L\to\infty}V^{-1}\E\log\mu_{L,J}^{\otimes k}(\exp(h U_k)).
\]
These limits exist by the boundary estimate in \cite{pressure}. Derivatives at zero below are one-sided.

\begin{theorem}\label{curves}
For every $k\ge2$,
\begin{equation}\label{slopes}
 P_k'(0+)=q_*,\qquad
 q_0-\frac{q-q_0}{k-1}\le P_k'(0-)\le q_0 .
\end{equation}
For $0<u<1$,
\begin{equation}\label{dis}
 D_L(u)\longrightarrow D(u)=D_0+\|b-\E[b\mid Y]\|^2,\qquad
 D(0+)=D_0 .
\end{equation}
\end{theorem}

\begin{proof}
First compare with two joint laws of replicas. In both, draw the full disorder, and evaluate only bonds inside the square. In the first, sample independently from $\rho_J$. In the second, draw the exterior spins from $\rho_J$ once and take independent interiors given this exterior and $J$. For either law, conditional on the full disorder, the relative entropy on the interiors with respect to $\mu_{L,J}^{\otimes k}$ is bounded by
$2k\beta\sum_{e\text{ crossing }\Lambda_L}|J_e|$. This follows for fixed exteriors by comparing the Hamiltonians and then by convexity for mixtures. In the first law $\E U_k/V=(1-1/L)q_0$. In the second the expression sums squared conditional means per site and is at least $(1-1/L)q_*$ since the conditioning field contains $\G$. The entropy inequality and the vanishing boundary cost therefore give
\[
 P_k(h)\ge h q_0\quad (h<0),\qquad P_k(h)\ge h q_*\quad (h>0).
\]

For the reverse estimates let $p$ be the slope on the chosen side. Approach zero through differentiability points of $P_k$ on that side. At each point the finite-volume slopes converge by convexity. Choose a diagonal sequence of volumes tending to infinity with slopes tending to $p$. Uniformly root the laws tilted by $\exp(hU_k)$, normalized at each $J$. Every subsequential limit is stationary and obeys the uncoupled product Gibbs specification for the $k$ copies, by testing the conditional identities on fixed windows as $h\to0$. Thus every one-copy marginal together with $J$ has law $\nu$. The sum of the outgoing cross moments of copies one and two is $p$, by exchangeability and the vanishing boundary fraction. Conditional on $J$ and the exteriors of all copies outside a fixed large cube, the interior spins in the different copies are independent. Each conditional bond mean uses only $J$ and the corresponding exterior. Cauchy--Schwarz followed by reverse martingale convergence gives $p\le q_*$.

Let $\widetilde m_e$ be the tilted mean of $X_e^1$ in the finite system and $w_e$ that of $X_e^1X_e^2$. Then
\[
 \partial_{J_e}\widetilde m_e
 =\beta(1+(k-1)w_e-k\widetilde m_e^2).
\]
Gaussian integration by parts and convergence of the one-copy energy as in Section~\ref{noise} give, along the diagonal,
\[
 k\lim V^{-1}\E|\widetilde m|^2=q+(k-1)p .
\]
The limit without the factor $k$ is at least $q_0$. Indeed for any bounded continuous local field $v(J)$ translated to each root, test the square by $2v\cdot\widetilde m-|v|^2$. The normalized expectation converges to $2\langle v,b\rangle-\|v\|^2$ by one-copy convergence. Such tests approximate $b$ in $L^2$. This gives the lower bound on the left derivative. Together with the preceding comparisons this proves \eqref{slopes}.

Two independent copies of $J$ given $Y$ have correlation $1-u$ on each edge. Thus $D_L(u)$ is the loss in \cite[Theorem~3]{pressure} at noise time $-\log(1-u)$. That theorem gives existence of $D(u)$ for $u>0$ and
\[
 q-D(0+)=\lim_{k\to\infty}P_k'(0-)=q_0.
\]
To identify the whole curve let $m^{(L)}$ be the rooted finite means, zero on missing bonds, and $O$ the root position. Extend $J,G$ independently beyond the box. As functions of the centered disorder, the root averages of $m^{(L)}$ converge weakly in $L^2$ on outgoing bonds to $b$ by the same local tests as above. Consequently
\[
 \lim_L\|\E[m^{(L)}-b\mid Y,O]\|^2
 = q-D(u)-\|\E[b\mid Y]\|^2 .
\]
Indeed the cross term tests the rooted means against the fixed function $\E[\E[b\mid Y]\mid J]$. The left side is nonnegative and nonincreasing in $u$ since a noisier observation can be generated from a less noisy one by adding independent Gaussian noise after rescaling. The right side tends to zero as $u\downarrow0$ by local approximation of $b$. The common value is therefore zero throughout, giving \eqref{dis}.
\end{proof}

For two independent replicas from the free measure at the same $J$ define the site overlap
$R_L=V^{-1}\sum_{x\in\Lambda_L} S_x^1 S_x^2$.

\begin{theorem}\label{order}
For $t=\beta^2u/(1-u)$, $0<u<1$,
\[
 A(u)\le\min\{D(u),M(t)-q\}.
\]
The right limits of the three quantities $A(u),D(u),M(t)-q$ as $u\downarrow0$ are respectively $a_0,D_0,\Delta$. If $\limsup_L\E R_L^2>0$, then
\begin{equation}\label{rate}
 \lim_{u\downarrow0}\frac{A(u)}{u(\log(1/u))^3}=\infty .
\end{equation}
\end{theorem}
\begin{proof}
Conditioning on the sample gives $A_L(u)\le D_L(u)$. Given $J,H$ in \eqref{H}, the conditional spin probabilities are proportional to $\exp(H\cdot X)$ by the Gaussian likelihood. Write $m(H)$ for the bond means of this law. Thus $\E[X\mid J,H]=\E[X\mid H]=m(H)$ and
$\E[m_L\cdot m(H)]=\E[m_L\cdot X]=V q_L$. By orthogonality and \eqref{post}--\eqref{block},
\[
 M_L(t)-q_L=V^{-1}\E|m_L-m(H)|^2
 = A_L(u)+V^{-1}\E|f_{\Lambda_L}(H)-m(H)|^2 .
\]
Now use Theorems~\ref{thermo} and \ref{curves} and the limits $M_L(t)\to M(t)$ at $t>0$, $M(0+)=q_*$ from \cite[Theorem~3]{mixing}.

For $C_{ef}=\Cov_{\mu_{L,J}}(X_e,X_f)$ and any deterministic nonempty set $B$ of edges, \cite[Lemma~7]{predict} gives
\[
 \E\Var(m_{L,e}\mid Y,S)\ge
 \frac{\beta^2 u\,\E\sum_{f\in B}C_{ef}^2}
 {1+u((1+5\beta^2)|B|-1)}.
\]
Use the edges $f$ at minimum endpoint sup-norm distance $d(e,f)\le s=u^{-1/2}$ from $e$. There are at most $8(2\lfloor s\rfloor+1)^2\le72s^2$ such edges. Sum the inequalities and use Jensen's inequality to get
\[
 \limsup_L\E\sqrt{V^{-1}\sum_{e,f:\,d(e,f)\le s} C_{ef}^2}
 \le C_\beta\sqrt{A(u)/u}.
\]
If the ratio in \eqref{rate} stayed bounded along any sequence decreasing to zero, the left side divided by $(\log s)^{3/2}$ would stay bounded along the corresponding sequence of cutoffs. The sparse distance criterion of \cite[Theorem~6]{site} then gives $\E R_L^2\to0$.
\end{proof}

In particular, proving recovery alone would remove the constant term in \eqref{limit}. The remaining quantity is the error of predicting $z$ from the sample and noisy couplings. The decay required of this error at low temperature is open.

\end{document}